\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.65in,centering]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Average pinned distances in the rational plane},
  pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\title{Average pinned distances in the rational plane}
\author{Peiwei Wu}
\author{Qian Peng}
\subjclass[2020]{52C10}
\keywords{Pinned distances, rational plane, isosceles triangles, convex polygons}
\date{December 3, 2026}

\begin{document}
\begin{abstract}
For \(n\ge2\) points in the rational plane with no three collinear, the
sum of the numbers of distinct positive distances seen from the individual
points is at least \(n^2/2\). Some point therefore sees at least
\(\lceil n/2\rceil\) distances. This gives the rational-coordinate case of
the pinned question in Erd\H{o}s problem~1082 and implies Fishburn's
sum bound for convex polygons with rational vertices.
Equality holds precisely for two points, the vertices of a rhombus, or the
eight vertices of two concentric squares whose diagonals make an angle of
\(\pi/4\). The proof counts repeated distances across a partition into two
Gaussian integer parity classes. At equality, every distance from a pin
to the opposite class occurs exactly twice.
\end{abstract}
\maketitle

\section{Introduction}

For a finite planar point set \(P\) and a pin \(p\in P\), write \(D_P(p)\)
for the number of distinct positive Euclidean distances from \(p\) to
\(P\). In 1946 Erd\H{o}s~\cite{erdos46} conjectured that every convex
\(n\)-gon has a vertex \(p\) with \(D_P(p)\ge\lfloor n/2\rfloor\)
(Erd\H{o}s problem~982), and Fishburn~\cite{fishburn} later proposed the
stronger average bound \(\sum_{p\in P}D_P(p)\ge\binom n2\). For arbitrary
convex \(n\)-gons in \(\mathbb{R}^2\), bounds rely on controlling the
isosceles triangles produced by repeated distances; Nivasch, Pach,
Pinchasi and Zerbib~\cite{nppz} established
\(\max_{p\in P}D_P(p)\ge(13/36+\varepsilon)n-O(1)\) for an absolute
\(\varepsilon>0\). For point sets with no three collinear, Szemer\'edi asked the
analogous pinned question, recorded by Erd\H{o}s~\cite[p.~101, (6)]{erdos75}
as part of what is now \href{https://www.erdosproblems.com/1082}{Problem~1082}.
Harborth's eight-point example gives a negative answer over the reals, since
every point sees just three distances~\cite{ef,fishburn8}.
For rational sites the average itself reaches the proposed half bound.

\begin{theorem}\label{thm:main}
Let \(P\subset\QQ^2\) be a set of \(n\ge2\) points with no three
collinear. Then
\[
  \sum_{p\in P}D_P(p)\ \ge\ \frac{n^2}{2}.
\]
Consequently, some \(p\in P\) determines at least \(\lceil n/2\rceil\)
distinct positive distances.
\end{theorem}

Theorem~\ref{thm:main} gives the pinned bound for all rational point sets
with no three collinear. Applied to the vertices of a strictly convex
polygon with rational coordinates, it proves both the bound in Problem~982
and Fishburn's sum bound. For odd \(n\), the best pin sees at least one more
distance than a vertex of the real regular \(n\)-gon.

The arithmetic hypothesis enters in a single step: after a similarity, any
finite rational configuration splits into two nonempty Gaussian integer
parity classes so that within-class squared distances are even while
cross-class squared distances are odd. Every pin therefore sees disjoint
distance sets in the two classes. The inductive step rests on a bisector
quota balance: whenever a pair of points in the larger class already has an
equidistant witness inside its own class, fewer witnesses can appear in the
other class, since all equidistant witnesses lie on the same perpendicular
bisector. At equality this incidence count forces both parity classes to be extremal
and their cross-class distance groups to have size two
(Proposition~\ref{prop:eq}). These conditions determine all equality
cases (Theorem~\ref{thm:extreme}).

\section{Proof of Theorem~\ref{thm:main}}

For \(X,Y\subseteq P\), let \(T(X,Y)\) denote the sum, over pins \(p\in X\),
of the number of distinct positive distances from \(p\) to \(Y\). Write
\(I(X,Y)\) for the number of isosceles witnesses \((p,\{x,y\})\) with
\(p\in X\), distinct \(x,y\in Y\setminus\{p\}\), and \(|p-x|=|p-y|\).
Grouping the targets in \(Y\setminus\{p\}\) at each pin \(p\in X\) by
distance, a nonempty distance class of size \(j\) contributes \(1\) to
\(T(X,Y)\) and \(\binom j2\) to \(I(X,Y)\). Since \(\binom j2\ge j-1\)
for every integer \(j\ge1\) (with equality if and only if
\(j\in\{1,2\}\)), summing over all pins gives
\begin{equation}\label{eq:loss}
  I(X,Y)\ \ge\ |X||Y|-|X\cap Y|-T(X,Y).
\end{equation}
On the other hand, because no three points of \(P\) are collinear, the
perpendicular bisector of any unordered pair \(\{x,y\}\subset Y\) contains
at most two points of \(P\), whence
\begin{equation}\label{eq:bisector}
  I(P,Y)\ \le\ 2\binom{|Y|}{2}\ =\ |Y|(|Y|-1).
\end{equation}

The integer-lattice partition in \emph{Divide Points}~\cite{dividepoints}
separates all within-part distances from all cross-part distances.
After clearing denominators this gives the following lemma. We include the
parity argument in Gaussian integer notation.

\begin{lemma}\label{lem:split}
Every finite set \(P\subset\QQ^2\) with at least two points admits a
partition into nonempty subsets \(A,B\) such that
\[
  T(P,P)\ =\ T(P,A)+T(P,B).
\]
\end{lemma}
\begin{proof}
Clear denominators and identify the resulting points with Gaussian integers
in \(\ZZ[i]\). Translate one point to the origin and divide all points by
the largest common power of \(1+i\); these operations are similarities of
the plane, so they preserve collinearity and all distance equalities. Since
\(0\) now lies in the image and not every point is divisible by \(1+i\),
both residue classes modulo \(1+i\) are nonempty. For a Gaussian integer
\(z=x+iy\), the norm \(|z|^2=x^2+y^2\) is even precisely when \(1+i\)
divides \(z\). Hence, from any pin, every positive squared distance to its
own residue class is even and every squared distance to the other class is
odd. The two distance sets are therefore disjoint at every pin, yielding
\(T(P,P)=T(P,A)+T(P,B)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We induct on \(n\). For \(n=2\) both points see one positive distance,
giving a sum of \(2=2^2/2\). Suppose now that \(n\ge3\) and apply
Lemma~\ref{lem:split} to obtain a partition \(P=A\sqcup B\) into nonempty
parts of sizes \(a=|A|\) and \(b=|B|\); relabelling if necessary, assume
\(a\ge b\), so that \(a\ge2\).

First consider all distances to the smaller part \(B\). Combining
\eqref{eq:loss} and \eqref{eq:bisector} with \(X=P\) and \(Y=B\) gives
\begin{equation}\label{eq:minority}
  T(P,B)\ \ge\ b(n-1)-b(b-1)\ =\ ab.
\end{equation}

Next set \(U=T(A,A)\) and \(V=T(B,A)\). By the induction hypothesis on
\(A\), we have \(U\ge a^2/2\). Applying \eqref{eq:loss} to \((A,A)\) shows
that \(I(A,A)\ge a(a-1)-U\). Since \(I(A,A)+I(B,A)=I(P,A)\le a(a-1)\) by
\eqref{eq:bisector}, subtracting yields the cross-class bound
\begin{equation}\label{eq:quota}
  I(B,A)\ \le\ U.
\end{equation}
Let \(j_1,\ldots,j_V\) be the sizes of the \(V\) occupied distance groups
from pins in \(B\) to targets in \(A\). Because \(A\cap B=\emptyset\),
\[
  \sum_{i=1}^{V}j_i\ =\ ab,\qquad
  \sum_{i=1}^{V}j_i^2\ =\ ab+2I(B,A)\ \le\ ab+2U.
\]
By Cauchy--Schwarz, \(V\ge(ab)^2/(ab+2U)\). Set \(u_0=a^2/2\) and define
\(f(u)=u+(ab)^2/(ab+2u)\) for \(u\ge u_0\). Since \(a\ge b\), we have
\(ab+2u\ge ab+2u_0=a(a+b)\ge2ab\), and hence
\begin{equation}\label{eq:mono}
  f(u)-f(u_0)\ =\ (u-u_0)
  \left(1-\frac{2(ab)^2}{(ab+2u)(ab+2u_0)}\right)
  \ \ge\ \frac{u-u_0}{2}\ \ge\ 0.
\end{equation}
Therefore
\begin{equation}\label{eq:majority}
  T(P,A)\ =\ U+V\ \ge\ f(u_0)
  \ =\ \frac{a^2}{2}+\frac{ab^2}{a+b}
  \ \ge\ \frac{a^2+b^2}{2},
\end{equation}
where the final inequality uses \(a\ge b\). Adding \eqref{eq:minority} and
\eqref{eq:majority} via Lemma~\ref{lem:split} gives
\(T(P,P)\ge(a+b)^2/2=n^2/2\). Since the average of \(D_P(p)\) over
\(p\in P\) is at least \(n/2\) and each \(D_P(p)\) is an integer, some
\(p\in P\) satisfies \(D_P(p)\ge\lceil n/2\rceil\).
\end{proof}

\section{Equality structure, sharpness, and arithmetic limits}

Reading the equality conditions directly out of the inequalities
\eqref{eq:loss}--\eqref{eq:majority} reveals strong rigidity in extremal
configurations.

\begin{proposition}\label{prop:eq}
Let \(P\subset\QQ^2\) be a set of \(n\ge2\) points with no three collinear
such that \(\sum_{p\in P}D_P(p)=n^2/2\). Then \(n\) is a power of two.
Moreover, if \(n\ge4\) and \(P=A\sqcup B\) is any parity partition from
Lemma~\ref{lem:split}, then:
\begin{enumerate}
\item \(|A|=|B|=n/2\), and both \(A\) and \(B\) attain equality, i.e.,
\(T(A,A)=T(B,B)=(n/2)^2/2\);
\item every occupied distance from a pin in \(A\) to \(B\), and from a pin
in \(B\) to \(A\), occurs with multiplicity exactly \(2\);
\item every unordered pair of points in \(A\) (and likewise in \(B\)) has
exactly two points of \(P\) on its perpendicular bisector.
\end{enumerate}
\end{proposition}
\begin{proof}
Suppose \(n\ge3\) and \(T(P,P)=n^2/2\). In the proof of
Theorem~\ref{thm:main}, every inequality leading from \(T(P,P)\) to
\(n^2/2\) must be an equality. Since \(b\ge1\), equality in
\eqref{eq:majority} forces \(ab^2/(a+b)=b^2/2\), hence \(a=b=n/2\); in
particular \(n\) is even, so \(n\ge4\) and \(a=b\ge2\). Equality in
\eqref{eq:mono} then forces \(U=T(A,A)=a^2/2\), and swapping the symmetric
roles of \(A\) and \(B\) gives \(T(B,B)=b^2/2\). Inducting on \(n/2\)
shows that \(n\) must be a power of two (base case \(n=2\)).

With \(a=b\) and \(U=a^2/2\), we also have \(V=T(B,A)=a^2/2\), so equality
must hold in both \eqref{eq:quota} and Cauchy--Schwarz. Equality in
Cauchy--Schwarz implies that all group sizes \(j_1,\ldots,j_V\) are equal
to \(ab/V=a^2/(a^2/2)=2\), proving~(2) after swapping \(A\) and \(B\).
Finally, equality in \eqref{eq:quota} means \(I(A,A)+I(B,A)=I(P,A)=a(a-1)\),
so equality holds in \eqref{eq:bisector} for \(Y=A\) (and symmetrically
for \(Y=B\)), proving~(3).
\end{proof}

\begin{theorem}\label{thm:extreme}
Under the hypotheses of Theorem~\ref{thm:main}, equality holds precisely for two points, the vertices of a rhombus, or the eight vertices of two concentric squares with their diagonals at \(\pi/4\) to one another.
\end{theorem}
\begin{proof}
Call a point set \emph{extremal} if it attains equality in Theorem~\ref{thm:main}. Repeatedly splitting an extremal set by Proposition~\ref{prop:eq} ends in pairs, so \(n\) is a power of two. For four sites, the two endpoints of each pair lie on the perpendicular bisector of the other pair. The two segments are perpendicular and bisect each other, so they are the diagonals of a rhombus.

Now split an extremal eight-point set into two rhombi \(C,D\). Write \(C=O+\{\pm u,\pm v\}\), with \(u\perp v\), using its diagonal pairs. For a pin \(p\in D\), its four targets in \(C\) are matched in equal-distance pairs. The bisector of \(O\pm u\) already contains \(O\pm v\), so no third site \(p\) lies there. The same holds with \(u,v\) exchanged. Thus the matching pairs \(O\pm u\) with \(O\pm v\). Summing the two squared distances on either side gives \(|u|^2=|v|^2\), making \(C\) a square. The matching also gives \((p-O)\cdot u=\pm(p-O)\cdot v\). Hence \(D\) lies on the two perpendicular angle bisectors of the diagonals of \(C\). Interchanging \(C,D\) shows that \(D\) too is a square. Neither line contains more than two vertices of \(D\), so each contains two and the pairs are disjoint. Two disjoint sides of a square are parallel, so these perpendicular lines must be its diagonals. The squares are concentric with the stated relative orientation.

Suppose sixteen sites attain equality, and let \(S=C\sqcup D\) be one eight-point half, written as above. Every pair in \(C\) or in \(D\) already has two bisector witnesses in \(S\), by Proposition~\ref{prop:eq} applied to \(S\). A pin \(p\) in the other half therefore sees four distinct distances to each square. Its distance groups into \(S\) have size two, so the lists to \(C,D\) agree. For a square of centre \(O\) and circumradius \(r\), the sum of the four squared distances from \(p\) is \(4(|p-O|^2+r^2)\). Thus the squares have equal radii and form a regular octagon. The centre \(O\) is the midpoint of opposite rational vertices. Two adjacent radius vectors therefore have rational dot product, yet that product is \(r^2/\sqrt2\) with \(r^2\) positive and rational. This rules out sixteen sites and hence every larger power of two.

Conversely, each vertex of a rhombus sees at most two distances. In the indicated pair of squares, a vertex sees two distances in its own square and at most two in the other by reflection in the line joining it to the common centre. Theorem~\ref{thm:main} forces equality in both cases. Two points attain the bound directly. For a strictly convex rational octagon attaining equality, take \((\pm3,\pm3)\), \((\pm5,0)\) and \((0,\pm5)\). From \((3,3)\) the squared distances within its square are \(36,72\) and those to the other square are \(13,73\), each occurring twice in the latter list.
\end{proof}

\begin{remark}[Why the \(n^2/2\) bound depends on \(\QQ^2\)]
Over \(\mathbb{R}^2\), regular odd \(n\)-gons satisfy
\(\sum_{p\in P}D_P(p)=\binom n2<n^2/2\). In fact, the \(n^2/2\) bound
already fails in the Eisenstein (triangular) lattice \(\ZZ[\omega]\),
where \(\omega=e^{2\pi i/3}\): the three vertices of a unit equilateral
triangle have no three collinear yet give \(\sum_{p\in P}D_P(p)=3<9/2\).
Arithmetically, Lemma~\ref{lem:split} succeeds in \(\QQ^2\) because the
prime \(2\) ramifies in \(\ZZ[i]\) as \(-i(1+i)^2\), leaving only two
residue classes modulo \(1+i\) with opposite norm parities, whereas \(2\)
remains inert in \(\ZZ[\omega]\), where \(\ZZ[\omega]/(2)\cong\mathbb{F}_4\)
has four residue classes and permits equidistant triangles.
\end{remark}

\section*{Formal verification}
The accompanying Lean~4.33.1 project (Mathlib \texttt{0df444a360ea})
proves Theorem~\ref{thm:main} for the Euclidean metric and verifies the
strictly convex eight-point example. Its counting proof sums
\((2a-bj)^2\ge0\) over occupied distance groups.
The project also verifies Proposition~\ref{prop:eq}, including the
power-of-two cardinality, the equal-sized extremal halves, every cross-class
multiplicity, and the bisector count for each same-class pair.
Theorem~\ref{thm:extreme} has a geometric proof in Section~3; its arithmetic
obstruction to equal radii is also verified in Lean. The accompanying
source bundle includes the build instructions and axiom report.
The \href{https://doi.org/10.5281/zenodo.24749631}{first version on Zenodo}
contains the original average bound and octagon certificate.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng selected the rational-coordinate pinned-distance
problem for investigation and directed the analysis of equality.
Codex assisted with the literature search, the counting and geometric
arguments, the Lean proofs, and drafting and revising the manuscript.


\begin{thebibliography}{9}
\bibitem{dividepoints} \emph{Divide Points}, problem E, Good Bye 2019,
  \href{https://codeforces.com/problemset/problem/1270/E}{Codeforces 1270E} (2019).
  See also AnandOza's parity argument in the
  \href{https://codeforces.com/blog/entry/72611}{editorial discussion}.
\bibitem{erdos46} P.~Erd\H{o}s,
  \href{https://doi.org/10.2307/2305092}{On sets of distances of \(n\) points},
  \emph{Amer. Math. Monthly} \textbf{53} (1946), 248--250.
\bibitem{erdos75} P.~Erd\H{o}s,
  On some problems of elementary and combinatorial geometry,
  \emph{Ann. Mat. Pura Appl. (4)} \textbf{103} (1975), 99--108.
\bibitem{ef} P. Erd\H{o}s and P. Fishburn,
  \href{https://doi.org/10.1016/S0012-365X(96)00145-8}{Distinct distances in finite planar sets},
  \emph{Discrete Math.} \textbf{175} (1997), 97--132.
\bibitem{fishburn8} P. C. Fishburn,
  \href{https://doi.org/10.1016/S0012-365X(01)00134-0}{A remarkable eight-point planar configuration},
  \emph{Discrete Math.} \textbf{252} (2002), 103--122.
\bibitem{fishburn} P.~Fishburn, Distances in convex polygons,
  in \emph{The Mathematics of Paul Erd\H{o}s I}, 2nd ed.,
  Springer, 2013, 483--492.
  \href{https://doi.org/10.1007/978-1-4614-7258-2_30}{doi:10.1007/978-1-4614-7258-2\_30}.
\bibitem{nppz} G.~Nivasch, J.~Pach, R.~Pinchasi and S.~Zerbib,
  The number of distinct distances from a vertex of a convex polygon,
  \emph{J. Comput. Geom.} \textbf{4} (2013), 1--12.
  \href{https://arxiv.org/abs/1207.1266}{arXiv:1207.1266}.
\end{thebibliography}
\end{document}